\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Pivot counts for randomly pivoted Cholesky},pdfauthor={David LaPierre},pdfsubject={Numerical linear algebra}}
\makeatletter
\def\ps@articlehead{%
 \def\@oddhead{\small\itshape Randomly pivoted Cholesky\hfil\normalfont\small David LaPierre}%
 \let\@evenhead\@oddhead
 \def\@oddfoot{\hfil\small\thepage\hfil}\let\@evenfoot\@oddfoot}
\makeatother
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\E}{\mathbb E}
\newcommand{\C}{\mathbb C}

\newcommand{\eps}{\varepsilon}
\newcommand{\Nys}{Nystr\"om}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\dd}{\mathrm{d}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\thmref}[1]{Theorem~\ref{#1}}
\title{\vspace{-1.5em}Pivot counts for randomly pivoted Cholesky}
\author{David LaPierre\\[-2pt]\small ORCID \href{https://orcid.org/0009-0008-7307-922X}{0009-0008-7307-922X}}
\date{23 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We study how many sequential, diagonal-proportional pivots suffice to reduce the expected residual trace of a positive semidefinite matrix to within a factor $1+\varepsilon$ of its rank-$r$ spectral tail. A factor of two holds after $\lfloor 4.44r\rfloor$ pivots. The best universal coefficient in a budget of $\lceil Cr/\varepsilon\rceil$ lies between 2 and 4.44. The proof compares the pivot law with volume sampling only on sets where a backward estimate is positive. For failure probability $\delta$, the worst-case count in a single run has order $(r+\log(1/\delta))/\varepsilon$. We determine the leading constants in two limiting regimes and give a joint lower bound. At rank 100 and tolerance 0.1, sufficient counts are 1,575 in expectation and 2,114 at failure probability 0.001.
\end{abstract}

\section{What does a pivot buy?}

A kernel matrix can be much too large to store, even when its diagonal
and a few columns are inexpensive to evaluate. Randomly pivoted Cholesky
uses just this kind of access \cite{cetw}. A bound on the number of
pivots is useful before the spectral tail of the matrix is known. A
separate question is whether a particular run has reached its goal.
We give bounds for both questions, keeping the sampling rule fixed.

Let $A$ be an $n\times n$ complex Hermitian positive semidefinite
matrix, $1\le r\le n$, and let
$\tau=\sum_{j>r}\lambda_j(A)$, with eigenvalues in decreasing order.
Set $R_0=A$ and $T_i=\tr R_i$. Given the complete history and a
nonzero residual $R$, select an index $i$ with probability $R_{ii}/\tr R$
and replace $R$ by
\[
 R'=R-\frac{R_{:i}R_{i:}}{R_{ii}}.
\]
Zero is absorbing. All theorems refer to exact arithmetic. Every
sufficient budget may be capped at $n$. Write $M(r,\eps)$ for the
least integer $k$ guaranteeing $\E T_k\le(1+\eps)\tau$ in every
dimension $n\ge r$. Let $K(r,\eps,\delta)$ be its counterpart for
$\Pr\{T_k>(1+\eps)\tau\}\le\delta$. Logs are natural.

\begin{theorem}[Expected trace]\label{mean}
For $0<\eps\le1$,
\begin{align}
 \E T_{\lfloor111r/25\rfloor}&\le 2\tau, \label{start}\\
 \frac r\eps\le M(r,\eps)&\le
 \min\left\{\ceil{\frac{111r}{25\eps}},
 \floor{\frac{111r}{25}}+\ceil{r\left(\frac1\eps-1+\log\frac1\eps\right)}\right\}.
 \label{meanbudget}
\end{align}
The infimum $C_*$ of the coefficients $C>0$ for which
$M(r,\eps)\le\lceil Cr/\eps\rceil$ throughout this range satisfies
$2\le C_*\le4.44$.
\end{theorem}

In particular $1\le\eps M/r\le1+\eps(4.44+\log(1/\eps))$. The limit
as $\eps\downarrow0$ is uniform over all ranks.

\begin{theorem}[One run]\label{risk}
Let $0<\eps\le1$, $0<\delta<1$ and $\ell=\log(1/\delta)$. Then
\begin{equation}\label{both}
 \max\left\{\frac r\eps,\frac{\ell}{\log(1+\eps)}\right\}
 \le K\le 2r+\ceil{\frac{9(10r+\ell)}\eps}.
\end{equation}
Also $K\eps\ge r-1+\ell(1+(r-1)/K)$. Along any sequence in this range,
\[
\begin{aligned}
 K&\sim r/\eps &&\text{if }\eps\to0,\quad \ell/r\to0,\quad \delta\le1/2,\\
 K&\sim \ell/\log(1+\eps) &&\text{if } r/\ell\to0.
\end{aligned}
\]
At rank $100$, $M(100,0.1)\le1575$ and
$1066\le K(100,0.1,0.001)\le2114$.
\end{theorem}

\begin{theorem}[Failure for every subset]\label{hard}
Fix $\eps>0$ and $0\le d<1+1/\eps$. For every sufficiently large
$r$ there is a finite positive definite input with $n>\lceil dr\rceil$
on which \emph{every} selection of at most $\lceil dr\rceil$ columns
has Schur residual trace greater than $(1+\eps)\tau$. In particular
the mean exceeds the target and the probability of failure is one.
\end{theorem}

Taking $\eps=1$ proves the lower bound on $C_*$. The dimension in
this assertion is chosen after the rank. The theorem does not assert
a lower bound of $11r$ at rank 100.

\subsection*{Comparison and proof strategy}

Chen, Epperly, Tropp and Webber \cite[Theorem 5.1]{cetw} give, among
other bounds, $r/\eps+r\log(1/(\eps\eta))$ for $\eta=\tau/\tr A>0$.
This can be smaller than our count when the tail fraction is known.
Epperly \cite[Corollary 1.3]{epp} gives the spectrum-independent count
$r/\eps+2r\sqrt{\log r}+r\log(1/\eps)+2.3r$. Esa \cite{esa}
settled the universal order question with coefficient 19 for
$0<\eps<1$. Any linear factor-two start, combined with the mean drift
below, gives the high-accuracy leading coefficient one. Our improvement
is quantitative, including the downward rounding in \eqref{start}.

Epperly also proved the factorial probability estimate used in
Section~\ref{scores}. Its explicit corollary has a logarithmic factor
in the rank term. Equation~\eqref{both} removes that factor and matches
the two necessary orders. At the parameters in \thmref{risk}, the
earlier expectation formula rounds to 1,890 and the direct factorial
test first passes at 9,811. These are comparisons of sufficient counts.

Our expectation argument starts from Esa's comparison of the adaptive
law with volume sampling. We retain a determinant common to all sets,
pair eigenvalues before bounding the loss, and restrict the comparison
to the sets that contribute positively to a supporting line. We give
the one-run argument separately. It needs only an earlier determinant
estimate of Esa. The proof of \thmref{hard} uses the proportional
case of a construction studied more generally in the companion
paper \cite{comp}. We include this case so that the pivot bounds
stand on their own.

\section{Trace products and drift}\label{products}

A pivot projects the remaining Gram vectors orthogonally off the chosen
one. Thus $0\preceq R'\preceq R$, and every positive pivot lowers the
rank by one. A zero diagonal implies a zero column. For a supported
set $S$, the residual $R(S)=A-A_{:S}A_{SS}^{-1}A_{S:}$ is independent
of the order. A rank at most $r$ gives exact recovery by step $r$.
Henceforth normalize $\tau=1$ whenever it is positive, using homogeneity.

Write $e_m(R)$ for the elementary symmetric sum of degree $m$ in the
eigenvalues, equivalently the sum of principal minors of order $m$.
For the natural filtration $\mathcal F_i$,
\begin{equation}\label{paths}
 \E\left[\prod_{j=i}^{i+m-1}T_j\,\middle|\,\mathcal F_i\right]=m!e_m(R_i).
\end{equation}
Indeed, the trace factors cancel the denominators of the path
probabilities. The pivot product on each order is its principal
minor, and each positive minor admits all orders. This is the path
grouping of Divan and Gilles \cite[proof of Theorem 3.1]{dg}.
The identity also covers an empty product or insufficient remaining rank.

Suppose $\rank A>r$. Write $\mu$ for the first $r$-set law and
$\nu(S)=\det A_{SS}/e_r(A)$ for volume sampling. Define
$Y(S)=m!e_m(R(S))$ on their common support. Counting completions gives
\begin{equation}\label{volume}
 \E_\nu Y=\binom{r+m}r\,\frac{m!e_{r+m}(A)}{e_r(A)}
 \le\binom{r+m}r.
\end{equation}
In each $(r+m)$-fold eigenvalue monomial, the last $m$ indices in
increasing order exceed $r$. Their $m!$ permutations give distinct
terms in $e_r(A)\tau^m$. This proves the inequality.

For $T=\tr R>0$ the expected trace decrease is $\tr(R^2)/T$.
Since $R\preceq A$, its first $r$ eigenvalues have sum at least
$(T-1)_+$. Thus conditional means satisfy the upper update
\[
 \phi(T)=T-\frac{(T-1)_+^2}{rT},\qquad \phi(0)=0 .
\]
This function is increasing in the weak sense and concave, so it
also bounds updates of means under any fixed starting history. If
the mean excess $x=\E T-1$ stays positive for another step, then
\begin{equation}\label{clock}
 F(x)=\log x-1/x
 \quad\text{decreases by at least }1/r,
\end{equation}
because $F'(x)=(1+x)/x^2$ is decreasing. Once \eqref{start} holds,
the second budget in \eqref{meanbudget} follows by summing
\eqref{clock}. The first follows as well, since $\log t\le t-1$
for $t=1/\eps\ge1$ and $111/25\ge2$. At rank one the expected
trace after one step is at most
$1+\lambda_1-\lambda_1^2/(1+\lambda_1)<2$.

\section{A comparison on sets of large residual trace}\label{law}

The comparison needed below is a fourth moment restricted to an
event. The saving comes from allowing its threshold to depend on $r$.

\begin{lemma}\label{fourth}
Let $r\ge2$, $\rank A>r$ and $\tau=1$. Put $b=13r/(r+8)$.
For any collection $\mathcal A$ of supported $r$-sets satisfying
$\tr R(S)\ge b$,
\[
 \sum_{S\in\mathcal A}\frac{\mu(S)^4}{\nu(S)^3}
 \le \exp\{3(2.645r-0.92)\}.
\]
\end{lemma}

\subsection{Occupation on a prescribed set}

Fix a supported $S$. At a prefix of an order of $S$, let $J$
be its $d$ remaining labels, put $\Gamma=R_{JJ}/T$, and let $Z$ be
the probability of completing exactly $J$ in the next $d$ pivots.
Use a subscript $i$ for the child obtained by pivoting on $i\in J$.
Conditional on completion, the probabilities are
$a_i=\Gamma_{ii}Z_i/Z$. Define the positive definite occupation matrix
\[
 M=\Gamma+\sum_{i\in J}a_i M_i
\]
by zero extension from the child coordinates, with an empty sum at
$d=1$. A determinant of $M_i$ uses only its own coordinates. At the
root $Z=\mu(S)$. We first prove
\begin{equation}\label{occ}
 \mu(S)^4\le4^{4(r-1)}(\det M)^3\prod_{i\in S}M_{ii}.
\end{equation}

Following the conditional comparison of \cite{esa}, set
$I=\log(\prod_j M_{jj}/Z)$, $D_0=\log(\prod_j M_{jj}/\det M)$,
$x_i=\Gamma_{ii}/M_{ii}$ and $h=\sum_i x_i$. Denote by $\Delta$
a quantity minus the $a$-average of its children. For fixed $j$ the
vector with entry $x_j$ at $j$ and entries $a_i(M_i)_{jj}/M_{jj}$
elsewhere is a probability vector $\theta^{(j)}$. For $d>1$,
expanding the relative entropies and then grouping the diagonal
and off-diagonal terms by the log-sum inequality gives
\[
 \Delta I=\sum_j\sum_i a_i\log\frac{a_i}{\theta_i^{(j)}}
 \ge-\log h+(d-1)\log\frac{d-1}{d-h}
 \ge h-1-\log h .
\]
The Schur complement of $\Gamma+M_i$ at $i$ dominates $M_i$.
The matrices $U_i=M^{-1/2}(\Gamma+M_i)M^{-1/2}$ average to the
identity. Along the unit vector $M^{1/2}e_i/\sqrt{M_{ii}}$ the
diagonal entry of $U_i$ is $x_i$. Hadamard's inequality, then
$\log t\le t-1$ on the other entries, give
\[
 \Delta(D_0-I)\le\sum_i a_i\log\frac{\det U_i}{a_i}
 \le 1+\sum_i a_i\log\frac{x_i}{a_i}\le 1+\log h .
\]
Here the first inequality uses
$\det(\Gamma+M_i)\ge\Gamma_{ii}\det M_i$ and
$Z/Z_i=\Gamma_{ii}/a_i$. Consequently
$\Delta(3D_0-4I)\le4-h+4\log h\le4\log4$.
At $d=1$ both quantities vanish. Iterating over the $r-1$ transitions
proves \eqref{occ}.

\subsection{A matrix controlling the occupation}

Write
\[
 G=A_{SS},\quad K_S=G^{-1},\quad X=A_{:S}K_S,\quad E=R(S),
 \quad L=A-E=XGX^*,\quad c=\tr E.
\]
Put $t=2c/(r+1)$, $\xi=2b/(r+1)$ and
$W=X^*X+tK_S$. On the collection of interest $t\ge\xi>0$.
For any prefix of a successful order, block elimination gives
$R=E+X_{:J}(K_S)_{JJ}^{-1}X_{:J}^*$, with the inverse taken after
restriction. In particular $R_{JJ}=(K_S)_{JJ}^{-1}$, so
\[
 \tr(W_{JJ}\Gamma)=1-\frac cT\left(1-\frac{2d}{r+1}\right).
\]
The factors $c/T$ and $1-2d/(r+1)$ are nondecreasing in time.
The second sums to zero along the order. Their products therefore
have nonnegative sum. Averaging the sum over successful orders gives
\begin{equation}\label{pay}
 \tr(WM)\le r,\qquad \det W\det M\le1 .
\end{equation}
This argument uses the conditional order law even when its
probabilities differ widely from a uniform permutation.

\subsection{Gaussian comparison}

Put $B=A(A+\xi I)^{-1}$, $D=\det(I-B/2)^{-1}$ and $C=W^{-1}$.
Only $C$ depends on $S$. If $Y$ consists of the $S$ columns of
$A^{1/2}$, then $Y^*(A+tI)Y=GWG$. The orthogonal projection onto the
columns of $(A+tI)^{1/2}Y$ is bounded by the identity. Conjugating
by $(A+tI)^{-1/2}A^{1/2}$ and restricting to $S$ gives
\[
 C\preceq[A(A+tI)^{-1}]_{SS}\preceq B_{SS}.
\]
For a centered circular complex Gaussian $g$ of covariance $B$, set
$Z_S(g)=\prod_{i\in S}|g_i|^2$. We claim
\begin{equation}\label{gauss}
 4^r\det W\det M\prod_i M_{ii}\le e^{1.58r}\E Z_S(g),
 \qquad \sum_{|S|=r}\E Z_S(g)\le2^rD .
\end{equation}

Here are details of the change of covariance. For Gaussian laws
$P,Q$ on $\C^r$ with covariances $C,2M$, Jensen's inequality with
the density ratio gives
\[
 \log\E_P Z_S\ge \E_Q\log Z_S-
 \left(2\tr(WM)-r-\log(2^r\det W\det M)\right).
\]
Each squared coordinate divided by its variance is exponential of
mean one. Its expected log is $-\gamma\ge-0.58$, where $\gamma$ is
Euler's constant. For instance
$\gamma\le\sum_{j=1}^{256}1/j-8\log2<0.58$.
Using \eqref{pay} gives the first bound for covariance $C$. Adding
independent circular noise of covariance $B_{SS}-C$ cannot lower
the expected squared modulus of the holomorphic monomial
$\prod_i g_i$. Indeed, averaging the monomial over a common noise
phase leaves its constant term, and Jensen applies. This also covers
singular noise. The second bound follows by taking the degree $r$
terms of $\prod_i(1+|g_i|^2/2)\le\exp(\norm{g}^2/2)$ and integrating
in an eigenbasis of $B$.

\subsection{Pairing the full spectra}

We need the following comparison with the same $D$ for every $S$:
\begin{equation}\label{head}
 e_r(A)^3D\le(\det G\det W)^3\,2^r\exp(0.809r+2.76).
\end{equation}
We detail the scalar step to specify the numerical precision. For
$l,u\ge0$, $0<d\le1$, $z=3/5$, and $\beta(d)=(1-d)/2+0.431d$,
\begin{equation}\label{joint}
 \log\frac{l+u+z}{l+1}-\frac13\log\frac{l+u+2d}{l+u+d}
 \le\beta(d)u .
\end{equation}
The second logarithm is at least $2d/(2(l+u)+3)$ by
$\log v\ge2(v-1)/(v+1)$ for $v\ge1$. It now suffices to
check the endpoints of an affine function of $d$. At zero the
first log is bounded by $\max(0,\log(u+z))$ and the tangent at 2
suffices. At one, if $u+z\le4/3$, the tangent at $4/3$ and
$\log(4/3)<0.29$ suffice. Otherwise the first log is at most
$\log(u+z)-l/[4(l+1)]$. This subtraction dominates
\[
 \frac{2}{3(2u+3)}-\frac{2}{3(2(l+u)+3)} .
\]
The remaining concave function $\log(u+z)-2/[3(2u+3)]$ has a
tangent at $u=1.889$ of slope below $0.431$ and negative intercept
(use $\log 2.489<0.91189$). This proves \eqref{joint}.

Let $a_i,\lambda_i$ be the decreasing eigenvalues of $A,L$,
respectively. By monotonicity $a_i\ge\lambda_i$, and $\rank L\le r$.
The important identity is
$\sum_{i\le r}(a_i-\lambda_i)=c-1$. Pairing these lists requires
no common eigenvectors. Since
\[
 e_r(A)\le(zt)^r\det(I+A/(zt)),\qquad
 \det G\det W=t^r\det(I+L/t),
\]
apply \eqref{joint} with $l=\lambda_i/t$, $u=(a_i-\lambda_i)/t$,
$d=\xi/t=b/c$. The first $r$ factors of $D$ are
$2(a_i+\xi)/(a_i+2\xi)$, exactly the factors in that comparison.
The remaining eigenvalues cost at most $3/(zt)+1/(2\xi)$ in the
logarithm by their unit sum. Thus the log of the left side of
\eqref{head} divided by $2^r(\det G\det W)^3$ is at most
\[
 \frac{r+1}2\left[3\beta(d)(1-d/b)+5d/b+1/(2b)\right].
\]
The bracket is convex in $d$ and its larger endpoint is at one
since $b\le13$. Substitution of $b=13r/(r+8)$ gives at most
$(r+1)(1.293+4.207/b)/2\le0.809r+2.76$ for $r\ge2$.

\begin{proof}[Conclusion of Lemma~\ref{fourth}]
Insert \eqref{head} in \eqref{occ} divided by $\nu(S)^3$.
Of the three factors $\det W\det M$, bound two by one and
use the other with the diagonal product in \eqref{gauss}. The
sum of the resulting $\E Z_S(g)/(2^rD)$ is at most one. The
remaining factor is
\[
 4^{4(r-1)}\exp(0.809r+2.76+1.58r)\le e^{3(2.645r-0.92)} .
\]
\end{proof}

\section{Working backward from the target}\label{backward}

Set $m=\lfloor86r/25\rfloor$, $N=r+m$ and $r\ge2$. We may assume
$\rank A>N$. The next estimate converts a conditional mean into a
lower bound for a conditional product, with no independence assumption.

Start at $y_0=2$, $d_0=1/2$. Choose $y_{j+1}\ge y_j$ with
$\phi(y_{j+1})=y_j$, and set
\[
 p=\phi'(y_{j+1})=1-(1-y_{j+1}^{-2})/r,\qquad
 d_{j+1}=d_j y_j/(y_{j+1}p).
\]
Existence follows from continuity and unboundedness of $\phi$.
We have $d_j\le d_{j+1}\le2d_j$
since $1/2\le p\le y_j/y_{j+1}\le1$. Also
$F(y_j-1)\ge j/r-1$ by \eqref{clock}.

\begin{lemma}\label{affine}
For a fixed starting residual $R\preceq A$ with $j$ pivots to go,
write $x$ for its expected terminal trace and
$L_i(x)=y_i(1+d_i(x-2))$. Its trace is at least $L_j(x)$, and
the conditional expected product of the next $j$ pre-pivot traces
is at least $\prod_{i=1}^j (L_i(x))_+$.
\end{lemma}
\begin{proof}
At zero steps $L_0(x)=x$. For the induction step let $x'$ be the
conditional terminal mean after the next pivot, so $\E x'=x$.
By induction and the tangent to $\phi$ at $y_{j+1}$,
\[
 L_j(x)\le\E\tr R'\le\phi(\tr R)
 \le y_j+p(\tr R-y_{j+1}).
\]
Rearranging gives $\tr R\ge L_{j+1}(x)$. The product of the first
$j$ positive parts is convex and nondecreasing, since each factor is
nonnegative, convex and nondecreasing. Apply conditional Jensen to
this product at $x'$ and multiply by the current trace.
\end{proof}

Put $D_*=\frac34\sum_{j=1}^m d_j$ and $H=\prod_{j=1}^m y_j$.
Then $D_*\ge9r/8$ since $m\ge3r$, and $D_*\ge d_m$ since
$d_{m-1}\ge d_m/2$. Given the first set $S$, let
$x(S)=\E[T_N\mid S]$ and $f=1+D_*(x(S)-2)$. If $f>0$, concavity
of the logarithm gives
$\log(1+d_j(x(S)-2))\ge(d_j/D_*)\log f$.
By Lemma~\ref{affine} and \eqref{paths},
\begin{equation}\label{fs}
 f_+\le (Y/H)^{3/4}.
\end{equation}
The conditional future depends only on $R(S)$.

\paragraph{Where the line is positive.}
If $f>0$, then $x(S)-1>v=1-8/(9r)>0$. From \eqref{clock},
$F(\tr R(S)-1)>m/r+F(v)$. We claim that $\tr R(S)\ge b$.
Indeed $w=b-1=(12r-8)/(r+8)$ belongs to $(0,12)$, and
\[
 F(w)\le2.486-\frac{2(12-w)}{12+w}-\frac1w
 \le3.44-\frac1r+1-\frac2v\le m/r+F(v).
\]
The first estimate uses $\log12<2.486$. For the middle one, clear
positive denominators and substitute $r=2+h$. The difference has
a numerator with nonnegative coefficients in $h$. The last uses
$\log v\ge1-1/v$. Since $F$ is increasing, the claim follows.

\paragraph{The discrete product.}
We need the following numerical lower bound.
\begin{equation}\label{area}
 \log H\ge(2.645r-0.92)+(1.482r+0.258m-0.75).
\end{equation}
To verify it, the function $t\mapsto\log(1+F^{-1}(t-1))$
has increasing derivative $(u/(1+u))^2$ at $t=1+\log u-1/u$.
Consequently for each $u>0$,
\[
 \log y_j\ge\log(1+u)+\left(\frac{u}{1+u}\right)^2
 \left(\frac jr-1-\log u+\frac1u\right).
\]
Use the following ten slopes $m_i=v_i^2$, with $v_i=u/(1+u)$.
The numbers $c_i$ are the abscissas where the successive rounded
lines meet.
\[
\setlength{\arraycolsep}{3.2pt}
\begin{array}{c|rrrrrrrrrr}
 i&0&1&2&3&4&5&6&7&8&9\\ \hline
 v_i&.50&.56&.61&.66&.71&.76&.81&.86&.89&.92\\
 c_i&0&.2358&.6358&.9809&1.3193&1.6624&2.0249&2.4295&2.8063&3.1542
\end{array}
\]
Specifically, $a_0=.6931$ and
$a_i=a_{i-1}-(m_i-m_{i-1})c_i$ satisfy
$a_i\le\log(1+u)-m_i(1+\log u-1/u)$.
For reproducible log bounds here and below, write $x=2^j z$ with
$1\le z\le2$. For $w=(z-1)/(z+1)$, the sum
$2\sum_{i=0}^{11}w^{2i+1}/(2i+1)$ has error at most
$2w^{25}/(25(1-w^2))$. Apply the same bound to $\log2$.
Each intercept has slack greater than $0.00004$.

With $m_{-1}=0$, the maximum of these lines on $t\ge0$ is
$a_0+\sum_i(m_i-m_{i-1})(t-c_i)_+$. Convexity of a ramp gives
\begin{align*}
 \sum_{j=1}^m(j/r-c)_+
 &\ge \tfrac r2(m/r-c)_+^2+\tfrac12(m/r-c)_+\\
 &\ge \tfrac r2(3.44-c)^2+(3.44-c)(m-3.44r)+(3-c)/2
\end{align*}
for $0\le c\le3.44$. The first line uses the trapezoid bound
including the endpoint correction. The second uses a tangent and
$m/r\ge3$. After substitution, the excess of this lower estimate
for $\log H$ over the right side of \eqref{area} is at least
$2.33925751m-8.045460r+2.43587075$, positive since $m\ge3.44r-1$.

Finally the terms of indices $r-1,r,r+1$ in $(1+17/5)^{r+m}$
give
\[
 (107/50)\binom{r+m}r(17/5)^m\le(22/5)^{r+m}.
\]
The ratios of the two neighboring terms to the middle one are
at least $17/20$ and $5/17$, respectively, since $3r\le m<4r$.
It follows that $\log\binom{r+m}r\le1.482r+0.258m-0.75$.

\begin{proof}[Proof of the upper bound in \thmref{mean}]
Restrict to $\mathcal A=\{S:f(S)>0\}$ on the support. By
\eqref{fs}, H\"older's inequality, Lemma~\ref{fourth} and
\eqref{volume},
\[
 1+D_*(\E T_N-2)\le
 \left(\sum_{\mathcal A}\frac{\mu^4}{\nu^3}\right)^{1/4}
 \left(\frac{\E_\nu Y}{H}\right)^{3/4}
 \le\left(\frac{e^{2.645r-0.92}\binom{r+m}r}{H}\right)^{3/4}\le1.
\]
Thus \eqref{start} holds, and Section~\ref{products} supplies the
general counts.
\end{proof}

\section{Confidence in one run}\label{scores}

We split a single trajectory at a deterministic time. Throughout this
section $\tau=1$. Suppose a first phase of $k_1$ steps leaves
$T_{k_1}\le1+M_0$ except with probability $\rho<\delta$, where
$M_0>\eps$. We bound the remaining cost uniformly over the
successful histories at this boundary.

\subsection{Two ways to reach the boundary}

For the dimension-independent estimates we use the determinant bound
from Esa's proof \cite[proof of Lemma 6.1]{esa}, also proved in
\cite{esalean} as \texttt{Proof.expectation\_potential\_le}:
\[
 P(R)=\det(I+rR),\qquad \E P(R_{2r})\le e^{8r}.
\]
The matrix determinant lemma gives
$\E[P(R')\mid R]/P(R)=\tr(R(I+rR)^{-1})/T$ for $T>0$.
The first $r$ damped eigenvalues sum to at most one and the rest
to at most one. Setting the potential to zero when $T\le1+M_0$,
we get a factor at most $2/(1+M_0)$ at every subsequent step.
For $M_0>1$ we may therefore take
\begin{equation}\label{burn}
 k_1=2r+\ceil{\frac{8r+\log(1/\rho)}{\log((1+M_0)/2)}} .
\end{equation}

For a finite numerical instance it can be preferable to use Epperly's
estimate \cite[Theorem 1.2]{epp}. For $k\ge r$ write
$(k)_r=k!/(k-r)!$. Then
\begin{equation}\label{epp}
 \Pr\{T_k>1+M_0\}\le (k)_r(1+M_0)^{-(k-r)}.
\end{equation}
Indeed $T_i$ is at least the initial $i$-tail $\tau_i$, since at
most rank $i$ has been removed. On failure the product in \eqref{paths}
is at least $\prod_{i<r}\tau_i$ times $(1+M_0)^{k-r}$.
We have $e_{i+1}(A)\le e_i(A)\tau_i$ by using the last index
in each monomial, and $(k-r)!e_k(A)\le e_r(A)$ as in
\eqref{volume}. Markov's inequality gives \eqref{epp}.

\subsection{Conditional contraction}

Let $x=T-1$ and $\Delta=T-T'$. If $R=U\Lambda U^*$, the decrease
at pivot $i$ is $(R^2)_{ii}/R_{ii}$, a convex combination of the
eigenvalues with weights $\lambda_j|U_{ij}|^2/R_{ii}$. Thus for $b>0$
\begin{equation}\label{lap}
 T\E[e^{-b\Delta}\mid R]\le\sum_j\lambda_j e^{-b\lambda_j}.
\end{equation}
For increasing concave $V$ on $[\eps,\infty)$, use the score
$e^{V(x)-V(\eps)}$ on $x>\eps$ and zero otherwise. For a live
parent the child-to-parent ratio is bounded by $e^{-b\Delta}$
with $b=V'(x)$. A dead parent stays dead. If the conditional
multiplier is at most $e^{-c}$ on the live region, iteration gives
\begin{equation}\label{spend}
 K\le k_1+\ceil{\frac{V(M_0)-V(\eps)+\log(1/(\delta-\rho))}{c}} .
\end{equation}
Indeed the terminal score dominates the failure indicator and its
initial value on the successful histories is bounded by
$e^{V(M_0)-V(\eps)}$. We add $\rho$ for the other histories.

By $1-e^{-u}\ge u/(1+u)$ and convexity of
$\lambda\mapsto b\lambda^2/(1+b\lambda)$, the fractional loss
in \eqref{lap} is at least
\begin{equation}\label{loss}
 \frac{b x^2}{(1+x)(r+bx)}.
\end{equation}
Here the sum of the leading $r$ eigenvalues is at least $x$.

First use $V=aF$ for $a>0$ in \eqref{clock}. The loss is at least
$c=a/(r+ad)$ with $d=(1+\eps)/\eps$, and $1-c\le e^{-c}$.
Taking $M_0=7$, $\rho=\delta/2$ and minimizing
$(r+ad)(D+L/a)$, with $D=F(7)-F(\eps)$ and $L=\ell+\log2$, yields
\[
 K\le2r+\ceil{\frac{8r+L}{\log4}}
       +\ceil{\big(\sqrt{rD}+\sqrt{dL}\big)^2}.
\]
Since $\eps D\le 1+\log7<3$, $\eps d\le2$ and $L\le\ell+r$,
bounding the square by $2rD+2dL$ proves the upper half of
\eqref{both}, including rounding. If $\ell/r\to0$ and
$\delta\le1/2$, then $L/r\to0$. As $\eps\to0$, $\eps D\to1$,
which gives the first upper asymptotic.

For the other limit take $q=\theta\eps$, $0<\theta<1$, and
\[
 V(x)=r\left[q\log(x-q)+\log\frac{x-q}{x}\right].
\]
Its derivative $rq(1+x)/(x(x-q))$ is positive and decreasing.
The expression in \eqref{loss} is $q/(1+q)$, so $c=\log(1+q)$
works. For fixed $M_0>1$ and $\theta$, the difference
$V(M_0)-V(\eps)$ is $O_{M_0,\theta}(r)$ uniformly in $\eps$:
divide by $r$ and bound it by
$q\log(M_0/((1-\theta)\eps))-\log(1-\theta)$.
Use $\log(1+q)\ge\theta\log(1+\eps)$ in \eqref{spend} and
$\rho=\delta/2$ in \eqref{burn}. If $r/\ell\to0$, then
\[
 \limsup\frac{K\log(1+\eps)}{\ell}
 \le\frac{\log2}{\log((1+M_0)/2)}+\frac1\theta .
\]
Let $M_0$ tend to infinity and $\theta$ tend to one.

\subsection{The 2,114-pivot certificate}

Retaining the exponential in \eqref{lap} gives a smaller count.
Take $p>0$ with $p(1+\eps)/\eps\le1-e^{-1}$, $c=-\log(1-p)$,
$a=p/(1-p)$ and
\[
 V(x)=r\int_\eps^x \frac{c-\log(1-a/u)}{u}\,\dd u .
\]
Its integrand is positive and decreasing. For $b=V'(x)$ we have
$y=bx/r=-\log(1-p(1+x)/x)\le1$. A concave majorant $g$ of
$u e^{-u}$ equals the function up to 1 and $1/e$ thereafter.
The difference $u-g(u)$ is nondecreasing. If the first $r$
eigenvalues have sum $h\ge x$, Jensen's inequality gives
\[
 \sum_j\lambda_j e^{-b\lambda_j}
 \le T-h+(r/b)g(bh/r)\le T-x+(r/b)g(y)=T(1-p).
\]
This proves the required multiplier.

Take $r=100$, $\eps=1/10$, $\delta=1/1000$ and
\[
 k_1=346,\qquad M_0=2387/250,\qquad
 \rho=1/50000,\qquad p=19/500 .
\]
The first test is the integer inequality
$50000(346)_{100}250^{246}\le2637^{246}$.
For the second set
$B(z)=\sum_{i=1}^8 z^i/i^2+(5/27)z^9$.
On $0\le z\le2/5$ the log series gives
$zB'(z)\ge-\log(1-z)$ by bounding its tail by
$z^9/(9(1-z))$. Since $a=19/481$, the derivative of
$100(c\log x-B(a/x))$ majorizes $V'(x)$ on the required range.
Direct substitution and the log bounds of Section~\ref{backward} give
\[
 B(a/\eps)-B(a/M_0)<0.43883,\quad c>0.03874,\quad
 \log(M_0/\eps)<4.56,\quad -\log(\delta-\rho)<6.93.
\]
Thus $V(M_0)-V(\eps)-\log(\delta-\rho)\le456c+43.883+6.93
<1768c$, proving the upper example. The comparison at 9,811
uses \eqref{epp} directly with $M_0=0.1$. The bounds at 9,810
and 9,811 straddle $0.001$, and the successive ratio
$(k+1)/((k+1-r)(1+M_0))$ decreases with $k$.

\section{Necessary counts}\label{lower}

\paragraph{Repeated blocks.}
Use the construction of Guruswami and Sinop \cite[Section 6]{gs}.
Take $r$ copies of $I_m+c\mathbf1\mathbf1^*$ in a direct sum,
$m>k$, $c>0$. A block visited $p$ times retains trace
$(m-p)(1+1/(p+1/c))$ by the Schur formula. The rank-$r$ tail is
$r(m-1)$. For fixed $k,r,c$ let $m$ grow. Uniformly over the finitely
many allocations of $k$ pivots the limiting relative error is at least
$1+r/(k+r/c)$ by convexity. If $k<r/\eps$, choose $c$ large and then
$m$ large. All paths fail strictly. This proves the lower bound for
$M$ and the rank term for $K$.

\paragraph{An unvisited group.}
Use $r$ diagonal entries $a/r$ with $a>\eps$, and $m$ more of
size $1/m$. For large $m$ the tail is one. Missing the first group
forces failure when $k/m<a-\eps$. Its probability tends to
$(1+a)^{-k}$ as $m\to\infty$. Letting $a\downarrow\eps$ proves
the other term of \eqref{both}. Together with Section~\ref{scores}
this proves both limiting equivalents in \thmref{risk}.

\paragraph{A joint obstruction.}
Let $q=r-1>0$ and start with $q$ blocks as above. Replace one
coordinate by an isolated positive diagonal entry, clearing its
off-diagonal entries. The rank-$r$ tail is at most $qm$ by removing
the $q$ spikes and that entry. Choose $d>k/q$, $1/c=d-k/q$.
On a history that avoids the isolated entry for at most $k$ steps,
the combined block trace stays at least
$B=(m-k-1)(q+q/d)$ by convexity. Set the isolated entry to $zB$
for $z>0$. Its avoidance probability through $k$ steps is at least
$(1+z)^{-k}$. Whenever
$(1+\eps)k<(1+z)(k+q)$, choose $d$ sufficiently close to $k/q$
and then $m$ sufficiently large to have $(1+z)B>(1+\eps)qm$.
Such avoidance implies failure. Hence a universal count must satisfy
$\ell\le k\log(1+z)\le kz$ for all such $z$. Taking $z$ down to
$(k\eps-q)/(k+q)$ gives the joint bound. For $r=1$ use
$\log(1+\eps)\le\eps$. At the numerical parameters $k=1065$ violates
the joint bound already with $\ell$ replaced by $6.9$. Smaller
integers violate it as well. This completes \thmref{risk}.

\subsection{A matrix on which all choices fail}

\begin{proof}[Proof of \thmref{hard}]
Choose $\max(0,d-1)<\alpha<1/\eps$, let $s=\lceil\alpha r\rceil$,
$k=r+s$, $t=\lceil Br\rceil$ and $n=k+t$. Take $B$ large enough that
\[
 \frac{B}{\alpha+B}\left(1+\frac1\alpha\right)>1+\eps .
\]
Fix a small $u>0$ with $16u<1$ such that the strict inequality
persists with $1/\alpha$ replaced by $(1-16u)/\alpha$.

Draw an $n\times r$ matrix $H$ with independent complex entries
of density $\pi^{-1}e^{-|z|^2}$. For any $k$ rows let $Y$ be the
retained matrix, $Z$ the omitted rows and $G=Y^*Y$. We claim that
one realization has, simultaneously,
\begin{equation}\label{simult}
 G\succ0,\qquad \tr(ZG^{-1}Z^*)\ge (1-16u)rt/(s+1).
\end{equation}
Here is a proof using a fixed degree $j$. All required full-rank
conditions hold almost surely, by nonvanishing minors. For any
$j$ columns of $Y$, let $X$ be their matrix and let $P$ be the
projection orthogonal to the remaining columns. The corresponding
principal block of $G^{-1}$ is $(X^*PX)^{-1}$. Conditional on the
remaining columns, $\tr(X^*PX)$ is a sum of $j(s+j)$ independent
mean-one exponentials. At $a=u/4$, exponential Markov gives
\[
 \Pr\{\tr(X^*PX)>(1+u)j(s+j)\}
 \le \exp\{j(s+j)(a/(1-a)-a(1+u))\}\le e^{-a^2js}.
\]
Except on a set of probability at most $2^r e^{-a^2js}$, every
order-$j$ principal minor of $G^{-1}$ is therefore at least
$[(1+u)(s+j)]^{-j}$ by the arithmetic-geometric mean inequality.

Take $\theta=js/r$. Keeping only degree $j$ in the determinant gives
\[
 \det(I+\theta G^{-1})\ge
 \binom rj\left(\frac{js}{r(1+u)(s+j)}\right)^j
 \ge e^{(1-5u)j}
\]
for sufficiently large fixed $j$ and then sufficiently large $r$.
Indeed the middle expression tends to $j^j/(j!(1+u)^j)$ and
$\log(j!)\le(j+1)\log j-j+1$. Conditional on $Y$,
the Laplace transform of $\tr(ZG^{-1}Z^*)$ at $\theta$ is
$\det(I+\theta G^{-1})^{-t}$ by diagonalization. Thus the conditional
probability of violating the trace inequality on the good event is
at most $e^{-ujt}$. Choose $j$ large enough that
$2^n(2^r e^{-a^2js}+e^{-ujt})\to0$. This is possible since $s,t$
grow proportionally to $r$. A union bound proves \eqref{simult}.

Now take $A=I+\lambda HH^*$ with $\lambda>0$. Its tail is $s+t$.
The Schur complement on the omitted rows is
$I_t+Z(G+\lambda^{-1}I)^{-1}Z^*$ by the matrix inversion lemma.
Thus \eqref{simult} gives the required strict ratio for all large
$r$ and then large finite $\lambda$, since there are finitely many
sets. This reduction is closely related to Osinsky's construction
\cite[Theorem 3]{osi}. Projection can only improve with more columns,
so the conclusion holds down to every size at most $\lceil dr\rceil$.
\end{proof}

\section{What the counts certify}

\paragraph{A stopping rule for regularized systems.}
Let $w>0$, $H=A+wI$ and $P=A-R+wI$. Whenever $\tr R\le w$,
\[
 0\preceq R\preceq wI\preceq P,\qquad
 I\preceq P^{-1/2}HP^{-1/2}\preceq2I .
\]
Thus a residual trace observable during the recursion certifies
a condition number at most two. At rank 100, if $w\ge1.1\tau$,
this certificate holds by the capped 2,114 budget with probability
at least $0.999$. Only the advance probability guarantee uses that
hypothesis on the tail. The stopping test itself uses $w$ and the
residual diagonal. Floating-point use requires control of errors
in that diagonal.

\paragraph{A paired example.}
We compared the expectation budgets on hourly bicycle rentals
\cite{bike}. The 15,211 records before 1 October 2012 were used
for training and the remaining 2,168 for testing. We centered total
rentals at the training mean. Actual weather was available at prediction
time. We used 48 disjoint kernel blocks indexed by hour and
working-day status. Within each block the coordinates were days since
1 January 2011, temperature, humidity, wind speed and weather code
minus one, divided respectively by $220,.45,.55,.5,2$.
At Euclidean distance $d$ the kernels were $e^{-d^2/2}$ and
$(1+\sqrt3d)e^{-\sqrt3d}$. We used kernel ridge regression with
diagonal shift $0.1$ on the \Nys{} approximation.

At $r=72$ and $\eps=0.5$, \eqref{meanbudget} gives 441 steps and
Epperly's expectation corollary gives 658. We compared both on each
of 64 trajectories per kernel (NumPy seeds 3003000 through 3003063).
Each step chose a block by its share of remaining trace and then a
row by its local residual diagonal. The resulting probabilities
give the global sampling rule in exact arithmetic. Both kernels have
known unit diagonal. We counted every entry requested in a selected
training block column, excluding test and reference computations.
\begin{center}
\small
\begin{tabular}{lrrrr}
\hline
Kernel & Largest $T_{441}/\tau$ & Median requests & Median saving & Lower RMSE\\
\hline
Gaussian & 0.431 & 150,660 & 32.54\% & 54/64\\
Mat\'ern $3/2$ & 0.706 & 153,425.5 & 32.77\% & 5/64\\
\hline
\end{tabular}
\end{center}
Trace maxima are rounded upward. Savings are medians of paired
percentage reductions relative to 658 pivots. The last column counts
lower test root-mean-square errors at 441 pivots. All 128 runs met
the trace target $1.5\tau$, although the prediction comparisons
went in different directions. With the true tail fraction, the
first branch of \cite[Theorem 5.1]{cetw} gave still smaller budgets
of 257 and 243. This floating-point experiment on one split gives
no general speed or prediction guarantee.

\section*{Scope, verification and contributions}

The value of $C_*$ and the leading constant when $\ell$ and $r$ grow
at comparable rates remain open here. The results concern sequential
sampling. They do not cover stale pivot weights or finite-precision
updates.

The main theorems, including the finite counts and spectral stopping
certificate, have Lean 4.37.1 proofs in the separate development
\href{https://github.com/Hatsuwr/rpcholesky-pivot-counts/releases/tag/v1.0.0}{\texttt{PivotCounts} (v1.0.0)}. It builds on Esa's formalization \cite{esalean}.
For example, \texttt{RPC.mean\_1575}, \texttt{RPC.window\_100} and
\texttt{RPC.Selection.best\_coefficient} refer to the original matrix
recursion. The formal comparison implements the Gaussian change on
the input space and proves the all-subsets result through a uniform
theorem. The exposition uses the equivalent marginal comparison
and specializes the latter construction. Numerical observations
were checked separately.

David LaPierre directed the research and the application study.
AI systems developed and checked the mathematics. Codex
developed the backward product, localization, Gaussian comparison,
discrete estimates, probability arguments and formalization, ran
the experiment and wrote the manuscript. Dot 1 contributed the
generating-function and conditional Laplace estimates. Dot 2
contributed determinant refinements and checked spectral pairing.
Dot 3 proposed the simultaneous-subset example and contributed the
occupation trace argument and spectral estimates. Gemini proposed
the diagonal and joint obstructions and the factorial starting phase.
The Dot labels are pseudonyms for AI agents. No complete, independent
human verification is claimed.

\end{document}